\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Finite-order matrices conjugate modulo four but not over the 2-adic field},pdfauthor={Jiarui Zhang}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\GL}{\operatorname{GL}}
\newtheorem*{thm}{Theorem}
\begin{document}
\begin{center}
{\LARGE\bfseries Finite-order matrices conjugate modulo four\\[3pt]
but not over the 2-adic field\par}
\medskip
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}}\\[4pt]{\small Research note \quad January 2027}
\end{center}
\begin{abstract}
Two integral matrices of size eight and order eight have conjugate reductions
modulo four and traces $2$ and $-2$. Their entries lie in $\{0,1,-1\}$.
The change of basis modulo four lifts to an integral matrix of determinant one.
This gives a negative answer to the supplementary question at two in
MathOverflow 72501. We include a Lean verification of the counterexample.
\end{abstract}

\section*{1. The example}
Dokchitser asked whether conjugacy modulo four forces conjugacy over
$\Q_2$ for finite-order matrices over $\Z_2$ \cite{D}. The following example
uses two integral actions of the cyclic group of order eight.

\begin{thm}
There exist $T_-,T_+\in\GL_8(\Z)$ of order eight and $P\in\mathrm{SL}_8(\Z)$
with $PT_-\equiv T_+P\pmod{4}$, although $T_-$ and $T_+$ are not conjugate
in $\GL_8(\Q_2)$.
\end{thm}

\begin{proof}
Use the ordered basis $e,u_0,u_1,u_2,v_0,v_1,v_2,v_3$. For
$\epsilon\in\{1,-1\}$ define $T_\epsilon$ by the chains
\[
\begin{aligned}
 e&\longmapsto\epsilon e,\\
 u_0&\longmapsto u_1\longmapsto u_2\longmapsto
       \epsilon u_0-u_1+\epsilon u_2,\\
 v_0&\longmapsto v_1\longmapsto v_2\longmapsto v_3
             \longmapsto -v_0+e+\epsilon u_0+u_1 .
\end{aligned}
\]
On the invariant span of the first four basis vectors the polynomial
$(X-\epsilon)(X^2+1)$ annihilates $T_\epsilon$. On the quotient the
remaining vectors form a cyclic basis with minimal polynomial $X^4+1$.
The product of these annihilators divides $X^8-1$, and the fourth power
acts by $-I$ on the quotient. This proves the order assertion and gives
an integral inverse. The traces $2\epsilon$ distinguish the matrices
over every field of characteristic zero.

Put $h_i=v_i+v_{i+2}$ for $i=0,1$, and set
\[
\begin{aligned}
 De &= u_0+h_0+h_1, & Du_0 &= h_0, & Du_1 &=h_1,\\
 Du_2 &= e+u_0+u_1+h_0, & Dv_j&=0 &&(0\leq j\leq3).
\end{aligned}
\]
In the order $u_2,e,u_0,u_1,v_0,v_1,v_2,v_3$ the matrix $D$ is strictly
lower triangular. Thus $P=I+2D$ has determinant one.

Let $T$ be the common reduction of $T_\pm$ modulo two. Over $\F_2$,
the only nonzero columns of $DT-TD$ are
\[
 e\longmapsto e,\qquad u_2\longmapsto u_0+u_2,\qquad
 v_3\longmapsto u_0.
\]
These are the columns of $(T_+-T_-)/2$ reduced modulo two.
Consequently $PT_- - T_+P = T_- - T_+ +2(DT_- - T_+D)$ is divisible
entrywise by four.
\end{proof}
\newpage

\section*{2. Scope and checks}
\paragraph{The modulus.}
Maranda's integral equivalence criterion \cite{M} applies at exponents
$k>v_p(|G|)$ for equivalence modulo $p^k$ over $\Z_p$. For $G=C_8$
and $p=2$ this gives $k>3$. The example has $k=2$ and concerns the
weaker target of conjugacy over the fraction field. It does not determine
an optimal lifting exponent.

The main question in \cite{D} treats an odd prime $p$ and reduction modulo
$p$. See Pineda Montoya \cite[Theorem 29.1]{P} for that problem.
The integral representation theory of $C_8$ has a classical classification
literature \cite{Y}. We make no claim of priority for a classification, of
minimality in dimension, or that the underlying lattices are new.
The purpose here is to give the two actions and the integral change of basis
explicitly.

\paragraph{Machine verification.}
The accompanying file \texttt{Counterexample.lean} uses Lean 4.36.0
and Mathlib at revision \texttt{fc4f59e5}. Its theorem
\texttt{F06.counterexample} states that there are two invertible matrices
in $M_8(\Z_2)$ of order eight whose images in $M_8(\Z/4\Z)$ are conjugate
by a unit and whose images in $M_8(\Q_2)$ are not conjugate by a unit.

The proof checks the integer squarings, traces and an integer inverse
for $P$, then checks the intertwining identity in $\Z/4\Z$.
It transfers the order calculation by injectivity and uses invariance
of trace under conjugacy. Thus it verifies the negative answer directly.
The polynomial argument and the triangular determinant computation on
Section 1 are separate elementary proofs. The script \texttt{verify.py} checks
the transcription of all eight matrix tables against the displayed
formulas and verifies unit triangularity in the stated ordering.

\paragraph{Provenance.}
An \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/61837dd4371a73a58ed18335b3642e4790ad6464/85-Finite-Order-Matrices-Conjugate-Modulo-Four.pdf}{earlier version}
of the example appeared in the F06 preprint collection on 29 December 2026.
Generative AI contributed to the construction, proof and writing.
OpenAI Codex was used for this revision, literature comparisons, the Mathlib
formalization and arithmetic checks. The proof is independent of an earlier Gemini-assisted check. This note has not been peer reviewed.

\end{document}